\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Absolute continuity of near-critical planar random-cluster models with 2 < q < 4},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, Potts model, near-critical scaling limit, absolute continuity, mixing rate, energy field}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist[enumerate]{label=(\roman*),itemsep=2pt,topsep=4pt}
\setlist[itemize]{itemsep=2pt,topsep=4pt}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbf P}
\newcommand{\EE}{\mathbf E}
\newcommand{\TT}{\mathbb T}
\newcommand{\cX}{\mathcal X}
\newcommand{\cH}{\mathcal H}
\newcommand{\cC}{\mathcal C}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm d}
\newcommand{\ee}{\mathrm e}
\newcommand{\pc}{p_c}
\newcommand{\tc}{t_c}
\newcommand{\dtv}{d_{\mathrm{TV}}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\dist}{dist}
\newcommand{\paperdoi}{10.5281/zenodo.25620523}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{Absolute continuity of near-critical planar\\random-cluster models with \(2<q<4\)}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 24, 2026\\[3pt]\small\href{https://doi.org/\paperdoi}{\texttt{https://doi.org/\paperdoi}}}

\begin{document}
\maketitle

\begin{abstract}
We study the random-cluster model on the square lattice with \(2<q<4\), in a square of side \(n\), at a parameter \(p_n\) near the critical point \(\pc\). Let \(L(p)\) be the characteristic length. If \(n/L(p_n)\) is bounded, then every scaling limit at \(p_n\) and the scaling limit at \(\pc\) along the same subsequence are mutually absolutely continuous, with densities in every \(L^a\), \(a<\infty\). If \(n/L(p_n)\to\infty\), they are mutually singular. Both statements hold for all boundary conditions, on the torus, and for the infinite-volume measure restricted to the square, on both sides of \(\pc\). For \(q=3\) this proves the absolute-continuity half of a conjecture of Garban and Kupiainen on the three-state Potts model, for temperature shifts normalized by the characteristic length. We do not prove that the near-critical limit exists or is unique. For the shift \(\lambda n^{-6/5}\) printed in the conjecture, we show that absolute continuity of all limits is equivalent to the bound \(\Delta(n)\le Cn^{-4/5}\) for the mixing rate \(\Delta(n)\), which is open as far as we know. For \(q=4\) we obtain the same results under one explicit hypothesis. For percolation and for the Ising case \(q=2\) the near-critical limits are known to be singular. The proof is short. Every moment of the density is the exponential of a second difference of the logarithm of the partition function, so it is controlled by one-point functions, and no estimate of covariances near the boundary is needed. The proof uses the near-critical relations of Duminil-Copin and Manolescu and the exponent of the mixing rate. The exponent is taken from recent preprints that have not been refereed.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The question}

The random-cluster model, or FK percolation, with cluster weight \(q\) gives a configuration \(\omega\) of open and closed edges on a finite graph a probability proportional to
\[
 p^{\#\mathrm{open}}(1-p)^{\#\mathrm{closed}}q^{\#\mathrm{clusters}} .
\]
On \(\Z^2\) it is critical at \(\pc=\sqrt q/(1+\sqrt q)\) \cite{BD}, and for \(1\le q\le4\) the phase transition is continuous \cite{DST}. For integer \(q\ge2\) it represents the \(q\)-state Potts model, with \(p=1-\ee^{-\beta}\) at inverse temperature \(\beta\).

Take a square of side \(n\) and let \(p=p_n\) approach \(\pc\) as \(n\to\infty\). There is a window of values \(p_n\) in which the large clusters still look critical, but the law of the configuration may have changed. Is a scaling limit in this window absolutely continuous with respect to the critical one? For percolation it is not. Nolin and Werner \cite{NW} proved that near-critical interfaces are singular with respect to \(\mathrm{SLE}_6\). For the whole configuration singularity was proved by Aumann \cite{Aumann} and, with a simpler argument, by Garban, Pete and Schramm \cite{GPS}. Garban and Kupiainen \cite[Theorem~2.5]{GK} proved singularity for the Ising case \(q=2\). They conjectured that the answer is different for \(q=3\) and \(q=4\):

\begin{quote}
\emph{Conjecture 3 of \cite{GK}, in our words.} For \(q=3\) and \(q=4\), FK percolation at inverse temperature \(\beta_c+\lambda n^{-6/5}\) and \(\beta_c+\lambda n^{-3/2}\), respectively, has near-critical scaling limits as \(n\to\infty\). These limits, for example in the topology of quad crossings, are absolutely continuous with respect to the critical ones.
\end{quote}

They support it by two heuristic arguments. The first compares the shift of the mean of a count of crossings with its standard deviation. The second says that for \(q=3\) and \(q=4\) the energy is likely to exist as a random field, and that, if this field has exponential moments, the critical limit tilted by it should be the near-critical one. The powers \(6/5\) and \(3/2\) are the values \(1/\nu\) for the predicted correlation-length exponents \(\nu=5/6\) and \(\nu=2/3\).

We prove the second half of the conjecture for \(q=3\), and for all \(2<q<4\), if the shift is measured by the characteristic length instead of a pure power of \(n\).

\subsection{Results}

Fix \(q\in(1,4]\). Let \(\Lambda_R=\{-R,\dots,R\}^2\), with all edges between its vertices, and let \(\cC(\Lambda_R)\) be the event that an open path in \(\Lambda_R\) joins its left to its right side. Let \(\phi^0_{\Lambda_R,p}\) and \(\phi^1_{\Lambda_R,p}\) be the measures with free and with wired boundary condition, and \(\phi_p\) the measure on \(\Z^2\), which is unique for \(q\le4\). Following Duminil-Copin and Manolescu \cite[Definitions~1.2 and~1.5]{DM}, the \emph{characteristic length} is
\begin{equation}\label{eq:L}
 L(p)=\inf\bigl\{R\ge1:\ \phi_p[\cC(\Lambda_R)]\notin[\delta,1-\delta]\bigr\}\in[1,\infty]
\end{equation}
for a small fixed \(\delta>0\), and the \emph{mixing rate} is
\begin{equation}\label{eq:mix}
 \Delta_p(R)=\phi^1_{\Lambda_R,p}[\omega_e]-\phi^0_{\Lambda_R,p}[\omega_e],\qquad
 \Delta_p(r,R)=\phi^1_{\Lambda_R,p}[\cC(\Lambda_r)]-\phi^0_{\Lambda_R,p}[\cC(\Lambda_r)],
\end{equation}
where \(e\) is an edge incident to \(0\). We write \(\Delta\) for \(\Delta_{\pc}\). By \cite{DM}, \(L(p)\) is of the order of the correlation length, \(L(\pc)=\infty\), and
\begin{equation}\label{eq:scaling}
 |p-\pc|\asymp\frac1{L(p)^2\,\Delta(L(p))}\qquad(p\to\pc).
\end{equation}
So \(n\le AL(p)\) is, up to constants, the same as \(|p-\pc|\,n^2\Delta(n)\le K\) (Lemma~\ref{lem:window}). Put
\begin{equation}\label{eq:iota}
 \kappa=\frac{4\pi}{\arccos(-\sqrt q/2)},\qquad \iota=\frac{3\kappa}8-1 .
\end{equation}
For \(1<q<4\) the mixing rate has the exponent \(\iota\), that is \(\Delta(R)=R^{-\iota+o(1)}\); see Section~\ref{ssec:status} for the sources. We have \(\iota<1\) exactly when \(q>2\), and \(\iota=\frac45\) for \(q=3\).

Let \(B_n=\{0,\dots,n\}^2\). For a parameter \(p\) let \(\PP_{n,p}\) be one of the following laws. The setting is the same for all parameters that are compared.
\begin{itemize}
\item[(a)] The random-cluster measure \(\phi^{\xi_n}_{B_n,p}\), with any boundary condition \(\xi_n\) that does not depend on \(p\).
\item[(b)] The random-cluster measure on the torus \(\TT_n=(\Z/n\Z)^2\).
\item[(c)] The infinite-volume measure \(\phi_p\), restricted to the edges of \(B_n\).
\end{itemize}
In the setting (c) the restriction to a bounded window is essential. On the whole plane two different limits that are ergodic under translations are always mutually singular; see the remarks at the beginning of \cite[Section~2]{GK}.

Write \(\EE_{n,p}\) for the expectation, and \(M_{n,p}=\dd\PP_{n,p}/\dd\PP_{n,\pc}\). There is \(\eps_0=\eps_0(q)>0\), and ``\(p\) is near \(\pc\)'' means that \(|p-\pc|\le\eps_0\).

\begin{theorem}[Moments of the density]\label{thm:lattice}
Let \(2<q<4\) and \(\iota<\gamma<1\). For \(A\ge1\) and \(\alpha\in\R\) there is \(C=C(q,\gamma,A,\alpha)\) such that, for all \(p\) near \(\pc\), on either side, all \(1\le n\le AL(p)\) and all boundary conditions,
\begin{equation}\label{eq:lattice}
 \bigl|\log\EE_{n,\pc}\bigl[M_{n,p}^\alpha\bigr]\bigr|\le C\Bigl(\frac n{L(p)}\Bigr)^{2-\gamma}
\end{equation}
in the settings \textup{(a)} and \textup{(b)}. In the setting \textup{(c)} the left side is at most \(C\). In particular, if \(n/L(p_n)\) is bounded, then the laws \(\PP_{n,p_n}\) and \(\PP_{n,\pc}\) are mutually contiguous. If \(n/L(p_n)\to0\), their total variation distance tends to \(0\).
\end{theorem}

\begin{theorem}[Scaling limits]\label{thm:limits}
Let \(2<q<4\), let \(n/L(p_n)\) be bounded, and let \(S_n\) be any map from the configurations in \textup{(a)}, \textup{(b)} or \textup{(c)} to a separable metric space \(\cX\), the same map for both parameters. Suppose that along a subsequence the law of \(S_n\) under \(\PP_{n,\pc}\) converges weakly to \(P^0\), and the law of \(S_n\) under \(\PP_{n,p_n}\) converges weakly to \(P^1\). Then \(P^0\) and \(P^1\) are mutually absolutely continuous, and
\[
 \frac{\dd P^1}{\dd P^0}\in L^a(P^0),\qquad \frac{\dd P^0}{\dd P^1}\in L^a(P^1)\qquad\text{for every }a<\infty .
\]
\end{theorem}

An example of \(S_n\) is the set of quads crossed by the rescaled configuration, as a random element of the space \(\cH\) of Schramm and Smirnov \cite{SSG}. This space is compact, so subsequences as in the theorem exist. The next theorem shows that the window in Theorem~\ref{thm:limits} cannot be made larger.

\begin{theorem}[The window is sharp]\label{thm:sharp}
Let \(2<q<4\) and \(p_n\to\pc\), and let \(S_n\in\cH\) be the set of quads in the open unit square that are crossed by \(\frac1n\omega\). In each of the settings \textup{(a)}, \textup{(b)}, \textup{(c)} the following are equivalent.
\begin{enumerate}
\item \(n/L(p_n)\) is bounded.
\item \(\PP_{n,p_n}\) and \(\PP_{n,\pc}\) are mutually contiguous.
\item Whenever the laws of \(S_n\) at \(p_n\) and at \(\pc\) both converge along a subsequence, the two limits are mutually absolutely continuous.
\end{enumerate}
Along every subsequence with \(n/L(p_n)\to\infty\) on which both laws converge, the two limits are mutually singular.
\end{theorem}

For the pure powers in the conjecture this gives a criterion.

\begin{corollary}[The printed shift for \(q=3\)]\label{cor:power}
Let \(q=3\), \(\lambda\ne0\), and let \(p_n=1-\exp(-\beta_c-\lambda n^{-6/5})\) for large \(n\). In each of the settings \textup{(a)}, \textup{(b)}, \textup{(c)}:
\begin{enumerate}
\item If \(\sup_nn^{4/5}\Delta(n)<\infty\), then all common subsequential limits of the laws of \(S_n\) at \(p_n\) and at \(\pc\) are mutually absolutely continuous.
\item If \(\sup_nn^{4/5}\Delta(n)=\infty\), then some common subsequential limits are mutually singular.
\item If \(n^{4/5}\Delta(n)\to0\), then the near-critical limits are equal to the critical ones.
\end{enumerate}
\end{corollary}

By the preprints discussed in Section~\ref{ssec:status}, \(\Delta(n)=n^{-4/5+o(1)}\) for \(q=3\). This does not decide between the three cases.

\paragraph{The case \(q=4\).} Here \(\iota=\frac12\), and we need the following statement.
\begin{itemize}
\item[\textup{(H4)}] Let \(q=4\). There are \(c,\eta_0>0\) with \(\displaystyle\liminf_{R\to\infty}\Delta(\eta R,R)\ge c\,\eta^{1/2}\) for all \(0<\eta<\eta_0\).
\end{itemize}

\begin{theorem}\label{thm:four}
Let \(q=4\) and assume \textup{(H4)}. Then Theorems~\ref{thm:lattice}, \ref{thm:limits} and~\ref{thm:sharp} hold with \(\iota=\frac12\), and Corollary~\ref{cor:power} holds with \(\beta_c+\lambda n^{-3/2}\) and \(n^{1/2}\Delta(n)\) in place of \(\beta_c+\lambda n^{-6/5}\) and \(n^{4/5}\Delta(n)\).
\end{theorem}

An inequality that gives (H4) is displayed on p.~19 of the preprint \cite{CDHJKMX}, in the proof of (1.9) there. (The crossing event there belongs to another square. This changes \(\Delta(r,R)\) by a constant factor at most, by \cite[Lemma~4.11]{DM}.) The preprint has not been refereed and we have not checked this proof, so we keep (H4) as a hypothesis. There is a second source. Avérous et al.\ \cite{ADHLMfour} prove for \(q=4\) that the loops in simply connected domains with free boundary condition converge to the conformal loop ensemble with \(\kappa=4\). With this input the proof of \cite[Theorem~1.8]{LWZ} gives the inequality in (H4). That preprint has not been refereed either, and we have not checked it. The statement \(\Delta(R)=R^{-1/2+o(1)}\) alone, which is part of \cite[Theorem~1.2]{CDHJKMX}, would not be enough for our proof.

\subsection{What this says about the conjecture}

\emph{Proved.} For \(q=3\) and every shift with \(n/L(p_n)\) bounded, equivalently with \(|p_n-\pc|\,n^2\Delta(n)\) bounded, all limits are absolutely continuous with respect to the critical ones, in both directions. This does not depend on the topology, and it includes the three settings of \cite[Section~2]{GK}: the plane seen through a bounded window, and periodic, constant or free boundary conditions. For \(q=4\) the same holds under (H4).

\emph{Not proved.} First, we do not show that the near-critical limit exists or is unique, which is the first half of the conjecture. In the settings (a) and (b) it would follow from the joint convergence of \(S_n\) and of the normalized number of open edges at \(\pc\), if also \((p_n-\pc)n^2\Delta(n)\) converges; see Proposition~\ref{prop:tilt}. Secondly, for the printed powers \(n^{-6/5}\) and \(n^{-3/2}\) the absolute continuity of all limits is equivalent to \(\Delta(n)\le Cn^{-4/5}\) for \(q=3\), and under (H4) to \(\Delta(n)\le Cn^{-1/2}\) for \(q=4\). As far as we know these bounds are open. For \(q=4\) the prediction \(L(p)\approx|p-\pc|^{-2/3}(\log\frac1{|p-\pc|})^{1/2}\) of the renormalization group \cite[(2.18c)]{SS} and \eqref{eq:scaling} suggest that \(\Delta(n)\) is of order \(n^{-1/2}(\log n)^{-3/4}\). Then the shift \(\lambda n^{-3/2}\) would be too small to be seen in the limit, by case (iii) of the corollary. This is why we think that \(L(p)\) gives the natural normalization.

\subsection{Idea of the proof}\label{ssec:idea}

Let \(t=\log\frac p{1-p}\), let \(Z(t)\) be the partition function as a sum over \(\omega\) of \(\ee^{t|\omega|}q^{\#\mathrm{clusters}}\), where \(|\omega|\) is the number of open edges, and let \(F=\log Z\). If \(M\) is the density of the law at \(\tc+h\) with respect to the law at \(\tc\), then
\[
 \log\EE_{\tc}[M^2]=F(\tc+2h)-2F(\tc+h)+F(\tc)=\int_0^h\bigl(F'(\tc+h+s)-F'(\tc+s)\bigr)\,\dd s .
\]
All other moments have the same form, with weights. So \emph{every moment of the density is the exponential of a second difference of} \(\log Z\), and it is enough to bound one increment of \(F'(t)=\EE_t|\omega|\). This is a sum over edges of increments of \emph{one-point functions} \(\EE_t[\omega_e]\).

Consider an edge \(e\) at distance \(d\) from the boundary. By monotonicity in the boundary condition, \(\EE_t[\omega_e]\) differs from its value in infinite volume by at most \(\Delta_p(d)\), whatever the boundary condition is. The infinite-volume value moves by \(O(\Delta(n))\) in the window, by the results of \cite{DM}. So the increment of \(F'\) is at most of order
\[
 \sum_e\Delta(d(e))\approx n\sum_{d\le n}\Delta(d)\approx n^2\Delta(n) .
\]
The last step is where \(\iota<1\) enters, that is \(q>2\). The factor \(h\) is at most of order \(1/(n^2\Delta(n))\) in the window, so all moments are bounded.

A more direct way would be to bound \(F''=\Var|\omega|\). For this one needs the covariances of edges near the boundary. In \cite[Remark~2]{GK} the authors restrict their argument for \(q=2\) to the bulk because of these covariances. We avoid them completely. The passage from the lattice to the limit is a duality argument with bounded continuous functions. It does not use that the limit is unique, nor that quads have boundaries of measure zero.

For \(q=2\) one has \(\Delta(d)\asymp1/d\), and the sum above is larger than \(n^2\Delta(n)\) by a factor \(\log n\). This is the logarithm which makes the limits singular in \cite{GK}, see Section~\ref{sec:two}.

\subsection{Related work}

Duminil-Copin, Garban and Pete \cite{DGP} studied the near-critical window for \(q=2\). The general theory for \(1<q\le4\) is due to Duminil-Copin and Manolescu \cite{DM}. It provides the relation \eqref{eq:scaling}, the stability of the mixing rate and the bounds for covariances, and it is the basis of this paper. D'Alimonte and Manolescu \cite{DaM} described the clusters below \(\pc\) at the scale of the correlation length. Avérous and Mahfouf \cite{AM} studied the model with random edge parameters near \(\pc\). For the Ising model in a small magnetic field the near-critical limit of the magnetization field in a bounded domain is absolutely continuous with respect to the critical one, and the density is a normalized exponential of the total magnetization, see Camia, Garban and Newman \cite{CGN}.

One interface can behave differently from the whole configuration. Garban and Kupiainen \cite[Conjecture~2]{GK} expect that one near-critical interface is absolutely continuous with respect to the critical one for \(q=2\), although the configuration is not. Feng \cite{Feng} proved the corresponding statement for the interface of the Ising spins: its law is mutually absolutely continuous with respect to \(\mathrm{SLE}_3\), and the densities have uniformly bounded moments of all orders. That proof also estimates moments of a density through partition functions, and it has to show that a logarithm cancels. For \(q>2\) there is no logarithm, and the whole configuration can be treated.

We have not found a statement or a proof of Theorems~\ref{thm:lattice} to~\ref{thm:sharp} in the literature.

\subsection{Status of the inputs}\label{ssec:status}

The estimates for random-cluster measures in Section~\ref{sec:inputs} are published results of \cite{BD,DST,DM}. The exponent of the mixing rate for \(1<q<4\), in the form \eqref{eq:E} below, has two proofs.

The first is in \cite{PeiMix}. It starts from the convergence of the loops of the critical model to a conformal loop ensemble, which is stated in the OpenAI preprints \cite{OAIa,OAIf}, and from estimates of Liu, Wu and Zhuang \cite{LWZ}. They had derived the exponent under an assumption on the convergence in domains, and without it for \(q=2\). A public audit \cite{Jardine}, carried out with AI agents, concludes that the main theorem of \cite{OAIa} is not established by the proof as written. It reports no gap in \cite{OAIf}, but notes that it could not check the argument of Section~9 there line by line. The estimate in question is also used in \cite{OAIf}, so in our view the objection would apply there as well. AI readers examined this objection for us. The first two agreed with the audit. The later ones did not, and neither do we. The point is disputed. It is discussed in \cite[Section~1.3]{PeiMix}, and our check does not replace peer review.

The second proof is \cite[Theorem~1]{PeiTorus}. It uses no convergence of interfaces or loops, and none of the preprints \cite{OAIa,OAIf}. It starts from the six-vertex model on tori and rests on the Gaussian limit of its height function, which is taken from the preprints \cite{DKLM,ADHLM,OAIg}, and on earlier preprints of the author. So nothing in the present paper depends on the disputed point.

None of the preprints named here has been refereed, and this includes those of the author. We checked the statements that we use from \cite{DKLM,ADHLM,OAIg} with AI assistance, as described in \cite{PeiTorus}. No human referee has checked them, or this paper. The theorems for \(2<q<4\) are stated without conditions on this basis. The proofs use less than the exponent. It is enough that \eqref{eq:E} holds for one \(\gamma<1\) and one sufficiently large \(m\).

\section{Definitions and inputs}\label{sec:inputs}

\subsection{Random-cluster measures}

Let \(G\) be a finite graph, in our case a subgraph of \(\Z^2\) or a torus. A boundary condition \(\xi\) is a partition of the boundary vertices of \(G\); vertices in the same class are identified when clusters are counted. We use the parameter \(t=\log\frac p{1-p}\) and write \(p(t)=\ee^t/(1+\ee^t)\), so that \(\tc=\frac12\log q\) corresponds to \(\pc\) and \(0<\dd p/\dd t\le\frac14\). Then
\begin{equation}\label{eq:F}
 \phi^\xi_{G,p(t)}[\omega]=\frac{\ee^{t|\omega|}q^{k_\xi(\omega)}}{Z(t)},\qquad F(t)=\log Z(t),\qquad F'(t)=\sum_e\phi^\xi_{G,p(t)}[\omega_e],\qquad F''(t)=\Var(|\omega|)\ge0,
\end{equation}
where \(|\omega|\) is the number of open edges and \(k_\xi(\omega)\) the number of clusters. Here \(Z\) and \(F\) depend on \(G\) and \(\xi\). We use the following standard facts for \(q\ge1\) \cite{Grimmett}: the spatial Markov property, the FKG inequality, monotonicity in \(p\), and the comparison of boundary conditions, by which \(\phi^\xi_{G,p}\) lies stochastically between \(\phi^0_{G,p}\) and \(\phi^1_{G,p}\). In particular, \(\Delta_p(R)\) and \(\Delta_p(r,R)\) are nonincreasing in \(R\).

Let \(v(p)=\phi_p[\omega_e]\), which does not depend on \(e\). Let \(\Lambda_d(x)=x+\Lambda_d\), and
\[
 g(n)=n^2\Delta(n)\qquad(n\ge1).
\]
Since \(\phi_p[\cC(\Lambda_R)]\) is increasing in \(p\), the length \(L(p)\) is monotone on each side of \(\pc\) and decreases as \(|p-\pc|\) grows. The letters \(c,C\) stand for positive constants which may change from line to line. They depend on \(q\) only, and in Sections~\ref{sec:mixing} to~\ref{sec:ext} also on \(\gamma\), unless other arguments are shown. We write \(x\asymp y\) if \(cy\le x\le Cy\).

\subsection{Results from the literature}

Let \(1<q\le4\). The following holds for \(p\) near \(\pc\) on both sides. Numbers refer to the journal version of \cite{DM}.
\begin{itemize}
\item[(I1)] \emph{Quasi-multiplicativity.} There is \(a_1\in(0,1)\) with \(a_1\Delta(r)\Delta(r,R)\le\Delta(R)\le a_1^{-1}\Delta(r)\Delta(r,R)\) for \(1\le r\le R\) \cite[Theorem~1.6(ii) and Lemma~4.11]{DM}. Moreover, there is \(\delta_1>0\) with \(\Delta(r,R)\ge c(r/R)^{2-\delta_1}\) \cite[Proposition~1.8]{DM}.
\item[(I2)] \emph{Stability.} \(\Delta_p(R)\asymp\Delta(R)\) for \(1\le R\le L(p)\) \cite[Theorem~1.6(iii)]{DM}.
\item[(I3)] \emph{Scaling relation.} \(|p-\pc|\,g(L(p))\asymp1\) for \(p\ne\pc\). This is \cite[(1.27)]{DM} with \cite[Theorem~1.3]{DM} and (I1); see Remark~\ref{rem:p0}.
\item[(I4)] \emph{Covariances in the plane.} Let \(p\ne\pc\), and let \(e,f\) be edges at distance \(\ell\ge2\). Then
\[
 0\le\Cov_{\phi_p}(\omega_e,\omega_f)\le C\,\Delta(\ell\wedge L(p))^2\,\ee^{-c\ell/L(p)} .
\]
This is a display in \cite[Section~8.2.4]{DM}. It follows from (5.3), (5.4) and Remark~5.8 there, and from (I2).
\item[(I5)] \emph{Mixing.} There are \(b_0,c_0>0\) with the following property. Let \(R\ge b_0r\), let \(G\supset\Lambda_R\), and let the event \(A\) depend only on the edges of \(\Lambda_r\). Then \(|\phi^\psi_{G,p}[A]-\phi^\xi_{G,p}[A]|\le(r/R)^{c_0}\phi^\psi_{G,p}[A]\) for all boundary conditions \(\xi,\psi\), and for every \(p\in(0,1)\) \cite[Proposition~2.9]{DM}.
\item[(I6)] \emph{Crossings.} For \(\rho,\eps>0\) there is \(c>0\) such that, for \(n\le L(p)\), the probability that a rectangle with sides \(\rho n\) and \(n\) is crossed lies in \([c,1-c]\). This is uniform in the domain and the boundary condition, if the domain contains the \(\eps n\)-neighbourhood of the rectangle \cite[Theorem~2.1]{DM}.
\item[(I7)] \emph{Exponential decay at scale \(L\).} \(\phi_p[\Lambda_{L(p)}\leftrightarrow\Lambda_{L(p)}(x)]\le C\ee^{-c|x|/L(p)}\) for \(p<\pc\) \cite[Proposition~2.13]{DM}.
\item[(I8)] For \(p<\pc\), \(\phi_p[0\leftrightarrow\partial\Lambda_\ell]\) decays exponentially in \(\ell\). For \(p\ne\pc\), \(L(p)<\infty\) \cite{BD}.
\end{itemize}

\begin{remark}\label{rem:p0}
In \cite{DM} the relation (1.27) is proved for \(p>\pc\), and the case \(p<\pc\) is said to be identical. It also follows by duality. One choice in the proof needs a word. The proof uses a point \(p_0\in[\pc,p]\) with \(L(p_0)=R\,L(p)\), for a large constant \(R\). Since \(L\) takes integer values and may jump, there may be no such point. One can take
\[
 p_0=\inf\{u\in(\pc,p]:\ L(u)\le R\,L(p)\}
\]
instead. Put \(L=L(p)\) and \(\pi(u)=\phi_u[\cC(\Lambda_L)]\). For \(u<p_0\) we have \(L(u)>RL\), so \(|\pi(u)-\pi(\pc)|\le CR^{-\eps}\) by \cite[Theorem~1.4]{DM}, and this holds at \(u=p_0\) too, because \(\pi\) is continuous. For \(p_0<u\le p\) we have \(L\le L(u)\le RL\), so \(0\le\pi'(u)\le C(R)L^2\Delta_u(L)\) by \cite[Corollary~7.1]{DM}. The rest of the proof is as printed.
\end{remark}

The last input is the exponent of the mixing rate.
\begin{equation}\label{eq:E}
 \begin{minipage}{0.85\textwidth}
 For every \(\gamma>\iota\) there is \(m_\gamma\) such that, for every integer \(m\ge m_\gamma\), \(\Delta(\ell,m\ell)\ge m^{-\gamma}\) for all sufficiently large integers \(\ell\).
 \end{minipage}
\end{equation}
For \(1<q<4\) this follows from \cite[Theorem~1]{PeiTorus}, by which \(\Delta(r,R)=(r/R)^{\iota+o(1)}\) as \(R/r\to\infty\), uniformly in \(r\ge1\). It also follows from \cite[Theorem~1.1]{PeiMix}, by which \(\liminf_{R\to\infty}\Delta(\eta R,R)\ge c\,\eta^\iota\) for small \(\eta>0\). For \(q=4\) and \(\iota=\frac12\) it follows from (H4) in the same way.

\section{The mixing rate when \texorpdfstring{\(\iota<1\)}{iota < 1}}\label{sec:mixing}

From here to the end of Section~\ref{sec:ext} we assume that \(2<q<4\), or that \(q=4\) and (H4) holds. We fix \(\gamma\in(\iota,1)\).

\begin{lemma}\label{lem:M}
There is \(C\) with
\begin{equation}\label{eq:M}
 \Delta(\ell)\le C\Bigl(\frac n\ell\Bigr)^\gamma\Delta(n)\qquad(1\le\ell\le n).
\end{equation}
\end{lemma}
\begin{proof}
Let \(\gamma'=(\iota+\gamma)/2\). By \eqref{eq:E} we can choose an integer \(m\ge2\) with \(a_1m^{\gamma-\gamma'}\ge1\), and \(\ell_0\) such that \(\Delta(\ell,m\ell)\ge m^{-\gamma'}\) for \(\ell\ge\ell_0\). By (I1), \(\Delta(m\ell)\ge a_1m^{-\gamma'}\Delta(\ell)\ge m^{-\gamma}\Delta(\ell)\), hence \(\Delta(m^k\ell)\ge m^{-k\gamma}\Delta(\ell)\) for \(k\ge0\) and \(\ell\ge\ell_0\).

If \(\ell_0\le\ell\le n\), take \(k\) with \(m^k\ell\le n<m^{k+1}\ell\). By monotonicity \(\Delta(n)\ge\Delta(m^{k+1}\ell)\ge m^{-(k+1)\gamma}\Delta(\ell)\ge m^{-\gamma}(\ell/n)^\gamma\Delta(\ell)\). If \(\ell<\ell_0\le n\), then \(\Delta(\ell)\le1=\Delta(\ell_0)/\Delta(\ell_0)\le C(n/\ell_0)^\gamma\Delta(n)\le C(n/\ell)^\gamma\Delta(n)\). If \(n<\ell_0\), then \(\Delta(\ell)\le1\le\Delta(n)/\Delta(\ell_0)\).
\end{proof}

The bound \eqref{eq:M} with an exponent \(\gamma<1\) is all that we use about \(\iota\). It says more than \(\Delta(n)=n^{-\iota+o(1)}\), which allows long ranges of scales where \(\Delta\) decays faster than \(1/\ell\).

\begin{lemma}\label{lem:sums}
For \(1\le\ell\le n\):
\begin{enumerate}
\item \(\sum_{d=1}^n\Delta(d)\le Cn\Delta(n)\) and \(\sum_{d=1}^nd\,\Delta(d)^2\le Cn^2\Delta(n)^2\).
\item \(n\Delta(n)\ge c\) and \(g(n)\ge cn^{2-\gamma}\).
\item \(c(n/\ell)^{2-\gamma}\le g(n)/g(\ell)\le(n/\ell)^2\).
\item \(\Delta(n)\le C(\ell/n)^{c_0}\Delta(\ell)\).
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Insert \eqref{eq:M} and use \(\sum_{d\le n}d^{-\gamma}\le Cn^{1-\gamma}\) and \(\sum_{d\le n}d^{1-2\gamma}\le Cn^{2-2\gamma}\), which hold since \(\gamma<1\). (ii) Take \(\ell=1\) in \eqref{eq:M}, and note \(\Delta(1)>0\). (iii) Use \eqref{eq:M} and \(\Delta(n)\le\Delta(\ell)\). (iv) By (I1), \(\Delta(n)\le C\Delta(\ell)\Delta(\ell,n)\), and \(\Delta(\ell,n)\le(\ell/n)^{c_0}\) if \(n\ge b_0\ell\), by (I5) with \(A=\cC(\Lambda_\ell)\). If \(n<b_0\ell\) the claim is trivial.
\end{proof}

\begin{lemma}[The window]\label{lem:window}
For \(K>0\) there is \(A=A(q,\gamma,K)\ge1\) such that \(|p-\pc|\,g(n)\le K\) implies \(L(p)\ge n/A\), for \(p\) near \(\pc\). Conversely, if \(n\le AL(p)\), then \(|p-\pc|\,g(n)\le C(A)\,(n/L(p))^{2-\gamma}\).
\end{lemma}
\begin{proof}
Let \(p\ne\pc\) and \(L=L(p)\). If \(L<n\), then Lemma~\ref{lem:sums}(iii) and (I3) give \(K\ge|p-\pc|\,g(n)\ge c(n/L)^{2-\gamma}|p-\pc|\,g(L)\ge c(n/L)^{2-\gamma}\). For the converse, if \(n\le L\), then \(g(n)\le C(n/L)^{2-\gamma}g(L)\). If \(L<n\le AL\), then \(g(n)\le A^2g(L)\le A^2(n/L)^{2-\gamma}g(L)\). Use (I3).
\end{proof}

\section{One-point functions}\label{sec:one}

\begin{lemma}\label{lem:onepoint}
Let \(G\) be a finite subgraph of \(\Z^2\) or a torus. Let \(x\) be a vertex and \(d\ge1\) such that \(G\) contains \(\Lambda_d(x)\) with its edges, and let \(e\) be an edge incident to \(x\). For all \(p\in(0,1)\) and all \(\xi\),
\[
 \bigl|\phi^\xi_{G,p}[\omega_e]-v(p)\bigr|\le\Delta_p(d).
\]
\end{lemma}
\begin{proof}
Condition on the edges outside \(\Lambda_d(x)\). By the spatial Markov property and the comparison of boundary conditions, \(\phi^\xi_{G,p}[\omega_e]\) lies between \(\phi^0_{\Lambda_d(x),p}[\omega_e]\) and \(\phi^1_{\Lambda_d(x),p}[\omega_e]\). So does \(v(p)\), for the same reason. These two numbers differ by \(\Delta_p(d)\).
\end{proof}

\begin{lemma}\label{lem:bulk}
For \(p\ne\pc\) near \(\pc\), \(|v(p)-v(\pc)|\le C\Delta(L(p))\).
\end{lemma}
\begin{proof}
\emph{Step 1. For \(p<p'\) near \(\pc\),}
\begin{equation}\label{eq:vint}
 v(p')-v(p)=\int_p^{p'}\frac1{u(1-u)}\sum_f\Cov_{\phi_u}(\omega_e,\omega_f)\,\dd u .
\end{equation}
First let \(p'<\pc\). In \(\Lambda_N\) with free boundary condition, differentiation in \(u\) gives \eqref{eq:vint} with \(\phi^0_{\Lambda_N,u}\) in place of \(\phi_u\). As \(N\to\infty\), \(\phi^0_{\Lambda_N,u}[\omega_e]\to v(u)\), and each covariance converges. We need a bound that is summable in \(f\), uniformly in \(N\) and \(u\). Let \(\omega\le\omega'\) be a coupling of \(\phi^0_{\Lambda_N,u}[\,\cdot\mid\omega_f=0]\) and \(\phi^0_{\Lambda_N,u}[\,\cdot\mid\omega_f=1]\), in which the cluster of \(f\) in \(\omega'\) is revealed first. When it has been explored, all other edges next to it are closed in both configurations. So the remaining edges have the same conditional law, and we can take \(\omega=\omega'\) there. Hence \(\omega_e\ne\omega'_e\) implies that \(e\) is connected to \(f\) in \(\omega'\), and with finite energy
\[
 0\le\Cov_{\phi^0_{\Lambda_N,u}}(\omega_e,\omega_f)\le C\phi^0_{\Lambda_N,u}[e\leftrightarrow f]\le C\phi_{p'}[0\leftrightarrow\partial\Lambda_{\dist(e,f)}] .
\]
By (I8) this is summable. For \(p>\pc\) use wired boundary conditions and duality. The dual configuration \(\omega^*_{e^*}=1-\omega_e\) has the same covariances, and its law has a free boundary condition and a parameter \(u^*<\pc\).

It remains to pass through \(\pc\). By uniqueness of \(\phi_p\), \(v=\sup_N\phi^0_{\Lambda_N,\cdot}[\omega_e]=\inf_N\phi^1_{\Lambda_N,\cdot}[\omega_e]\). This is a supremum and an infimum of continuous functions, so \(v\) is continuous. By monotone convergence \eqref{eq:vint} holds for \(p\le\pc\le p'\) too.

\emph{Step 2. For \(u\ne\pc\) near \(\pc\), with \(L=L(u)\), \(\sum_f\Cov_{\phi_u}(\omega_e,\omega_f)\le CL^2\Delta(L)^2\).} There are at most \(C(\ell+1)\) edges at distance \(\ell\) from \(e\). Those with \(\ell<2\) contribute at most \(C\le CL^2\Delta(L)^2\), by Lemma~\ref{lem:sums}(ii). By (I4) and Lemma~\ref{lem:sums}(i) the others contribute at most
\[
 C\sum_{\ell\le L}\ell\,\Delta(\ell)^2+C\Delta(L)^2\sum_{\ell>L}\ell\,\ee^{-c\ell/L}\le CL^2\Delta(L)^2 .
\]

\emph{Step 3.} Let \(u\) be between \(\pc\) and \(p\), or equal to \(p\), and let \(\rho=|u-\pc|/|p-\pc|\in(0,1]\). Then \(L(u)\ge L(p)\). By Lemma~\ref{lem:sums}(iii) and (I3), \((L(u)/L(p))^2\ge g(L(u))/g(L(p))\ge c/\rho\). So Lemma~\ref{lem:sums}(iv) gives \(\Delta(L(u))\le C\rho^{c_0/2}\Delta(L(p))\). With (I3) again,
\[
 L(u)^2\Delta(L(u))^2=g(L(u))\,\Delta(L(u))\le\frac C{|u-\pc|}\,\rho^{c_0/2}\,\Delta(L(p)).
\]
By Steps 1 and 2, \(|v(p)-v(\pc)|\le C\Delta(L(p))\int_0^1\rho^{c_0/2-1}\,\dd\rho\le C\Delta(L(p))\).
\end{proof}

\begin{lemma}[Increments of \(F'\)]\label{lem:osc}
For \(K>0\) there is \(C=C(q,\gamma,K)\) such that the following holds for all \(n\ge1\), for \(G=B_n\) with any boundary condition and for \(G=\TT_n\). If \(s_1<s_2\), if \(p(s_1),p(s_2)\) are near \(\pc\), and if \(|s_i-\tc|\,g(n)\le K\) for \(i=1,2\), then
\[
 0\le F'(s_2)-F'(s_1)\le Cg(n).
\]
\end{lemma}
\begin{proof}
The lower bound is \(F''\ge0\). Let \(p_i=p(s_i)\) and \(L_i=L(p_i)\). Since \(|p_i-\pc|\le|s_i-\tc|\), Lemma~\ref{lem:window} gives \(L_i\ge n/A\) with \(A=A(q,\gamma,K)\). We claim that
\begin{equation}\label{eq:claim}
 \Delta_{p_i}(d)\le C(K)\Delta(d)\quad(1\le d\le n),\qquad|v(p_i)-v(\pc)|\le C(K)\Delta(n).
\end{equation}
If \(d\le L_i\), the first bound is (I2). If \(L_i<d\le n\le AL_i\), then \(\Delta_{p_i}(d)\le\Delta_{p_i}(L_i)\le C\Delta(L_i)\le CA^\gamma\Delta(d)\), by monotonicity, (I2) and \eqref{eq:M}. The second bound is trivial if \(p_i=\pc\). Otherwise use Lemma~\ref{lem:bulk}, and \(\Delta(L_i)\le\Delta(n)\) if \(L_i\ge n\), or \(\Delta(L_i)\le CA^\gamma\Delta(n)\) if \(L_i<n\).

Let \(G=B_n\). For a vertex \(x\) let \(d(x)\) be the largest \(d\ge0\) with \(\Lambda_d(x)\subset B_n\), and for an edge \(e\) let \(d(e)\) be the larger value at its two ends. For each \(k\) at most \(16(n+1)\) edges have \(d(e)=k\). If \(d(e)\ge1\), then Lemma~\ref{lem:onepoint} at \(p_1\) and at \(p_2\), and \eqref{eq:claim}, give
\[
 \phi^\xi_{B_n,p_2}[\omega_e]-\phi^\xi_{B_n,p_1}[\omega_e]\le\Delta_{p_1}(d(e))+\Delta_{p_2}(d(e))+|v(p_2)-v(p_1)|\le C(K)\bigl(\Delta(d(e))+\Delta(n)\bigr).
\]
If \(d(e)=0\) we use the bound \(1\). By Lemma~\ref{lem:sums}(i) and (ii),
\[
 F'(s_2)-F'(s_1)\le C(K)\Bigl[(n+1)\Bigl(1+\sum_{k=1}^n\Delta(k)\Bigr)+n^2\Delta(n)\Bigr]\le C'(K)\,g(n).
\]
On the torus with \(n\ge3\) every vertex \(x\) satisfies \(\Lambda_d(x)\subset\TT_n\) with \(d=\lfloor(n-1)/2\rfloor\ge1\). There are \(2n^2\) edges, and \(\Delta(d)\le C\Delta(n)\) by \eqref{eq:M}. For \(n\le2\) the claim is trivial.
\end{proof}

\section{Moments and scaling limits}\label{sec:proofs}

\subsection{Moments of the density}

\begin{proposition}\label{prop:moments}
For \(K>0\) and \(\alpha\in\R\) there is \(C=C(q,\gamma,K,\alpha)\) such that the following holds for all \(n\ge1\), for \(G=B_n\) with any boundary condition \(\xi\) and for \(G=\TT_n\). Let \(|h|\,g(n)\le K\), let \(\mu\) and \(\nu\) be the random-cluster measures on \(G\) at the parameters \(\pc=p(\tc)\) and \(p(\tc+h)\), and let \(M=\dd\nu/\dd\mu\). Then
\[
 \bigl|\log\E_\mu[M^\alpha]\bigr|\le C|h|\,g(n)\le CK .
\]
\end{proposition}
\begin{proof}
We have \(M=\ee^{h|\omega|}Z(\tc)/Z(\tc+h)\), so \(\E_\mu[M^\alpha]=Z(\tc+\alpha h)Z(\tc)^{\alpha-1}Z(\tc+h)^{-\alpha}\) and
\begin{equation}\label{eq:second}
 \log\E_\mu[M^\alpha]=\bigl(F(\tc+\alpha h)-F(\tc)\bigr)-\alpha\bigl(F(\tc+h)-F(\tc)\bigr)=\alpha h\int_0^1\bigl(F'(\tc+\alpha hs)-F'(\tc+hs)\bigr)\,\dd s .
\end{equation}
All arguments \(t\) of \(F'\) satisfy \(|t-\tc|\,g(n)\le K'\) with \(K'=\max(1,|\alpha|)K\). If \(\max(1,|\alpha|)|h|\) is so small that all \(p(t)\) are near \(\pc\), then Lemma~\ref{lem:osc} with \(K'\) proves the claim. Otherwise \(|h|\ge c(\alpha)\). Then \(g(n)\le K/c(\alpha)\), and \(n\le N(q,\gamma,K,\alpha)\) by Lemma~\ref{lem:sums}(ii). For these \(n\) we use that \(0\le F'\) is at most the number of edges, which is at most \(C(N)g(n)\).
\end{proof}

For \(\alpha=2\) the three points in \eqref{eq:second} are \(\tc\), \(\tc+h\) and \(\tc+2h\). For \(\alpha=-1\) they are \(\tc-h\), \(\tc\) and \(\tc+h\), on both sides of \(\pc\). So it is important that the inputs hold on both sides.

\begin{proof}[Proof of Theorem~\ref{thm:lattice}]
\emph{Settings \textup{(a)} and \textup{(b)}.} Let \(p=p(\tc+h)\). By Lemma~\ref{lem:window}, \(|h|\,g(n)\le C|p-\pc|\,g(n)\le C(A)(n/L(p))^{2-\gamma}\le C(A)A^{2-\gamma}\), and Proposition~\ref{prop:moments} gives \eqref{eq:lattice}.

\emph{Setting \textup{(c)}.} Let \(b\ge b_0\) be an integer with \(b^{-c_0}\le\frac12\), let \(z\) be a vertex of \(B_n\) next to its centre, so that \(B_n\subset\Lambda_n(z)\), and let \(\Lambda=\Lambda_{bn}(z)\). This is a translate of \(B_{2bn}\). By (I5), \(\phi_p[A]\) and \(\phi^0_{\Lambda,p}[A]\) are within a factor \(2\) of each other for all events \(A\) on \(B_n\) and all \(p\). So \(M_{n,p}\) is within a factor \(4\) of the density \(M'\) of the restrictions to \(B_n\) of the two free measures on \(\Lambda\). This \(M'\) is a conditional expectation of the density on \(\Lambda\). By Jensen's inequality its moments of order \(\alpha\notin(0,1)\) are at most those on \(\Lambda\), which are bounded by the first part, because \(2bn\le2bAL(p)\). This bounds \(f(\alpha)=\log\EE_{n,\pc}[M_{n,p}^\alpha]\) from above for \(\alpha\notin(0,1)\). The function \(f\) is convex with \(f(0)=f(1)=0\), so \(f\ge0\) outside \((0,1)\), and \(-\alpha f(-1)\le f(\alpha)\le0\) for \(\alpha\in(0,1)\).

\emph{Contiguity and total variation.} If \(n/L(p_n)\) is bounded, then \(L(p_n)\to\infty\) and \(p_n\to\pc\). For events \(A\), \(\PP_{n,p_n}[A]\le\EE_{n,\pc}[M_{n,p_n}^2]^{1/2}\,\PP_{n,\pc}[A]^{1/2}\). The same holds with exchanged roles, since \(\EE_{n,p_n}[M_{n,p_n}^{-2}]=\EE_{n,\pc}[M_{n,p_n}^{-1}]\). This is mutual contiguity. In the settings (a) and (b),
\begin{equation}\label{eq:tv}
 2\dtv(\PP_{n,p},\PP_{n,\pc})=\EE_{n,\pc}|M_{n,p}-1|\le\bigl(\EE_{n,\pc}[M_{n,p}^2]-1\bigr)^{1/2}\le C(q,\gamma,A)\Bigl(\frac n{L(p)}\Bigr)^{(2-\gamma)/2}.
\end{equation}
In the setting (c), (I5) with a large \(b\) shows that \(\phi_p\) and \(\phi^0_{\Lambda,p}\), restricted to \(B_n\), have total variation distance at most \(b^{-c_0}\), for \(p=p_n\) and for \(p=\pc\). If \(n/L(p_n)\to0\), then \eqref{eq:tv} on \(\Lambda\) shows that the limit superior of \(\dtv(\PP_{n,p_n},\PP_{n,\pc})\) is at most \(2b^{-c_0}\). Let \(b\to\infty\).
\end{proof}

\subsection{Scaling limits}

\begin{proof}[Proof of Theorem~\ref{thm:limits}]
Write \(M_n=M_{n,p_n}\). By Theorem~\ref{thm:lattice}, \(\sup_n\EE_{n,\pc}[M_n^a]<\infty\) for every \(a\in\R\). Let \(f\ge0\) be bounded and continuous on \(\cX\), let \(a>1\) and \(a'=a/(a-1)\). Along the subsequence,
\[
 P^1(f)=\lim_n\EE_{n,\pc}[f(S_n)M_n]\le\sup_n\|M_n\|_{L^a(\PP_{n,\pc})}\,\lim_n\EE_{n,\pc}[f(S_n)^{a'}]^{1/a'}=C_a\|f\|_{L^{a'}(P^0)} .
\]
So \(f\mapsto P^1(f)\) extends to a bounded linear functional on \(L^{a'}(P^0)\), in which the bounded continuous functions are dense. Hence there is \(D\in L^a(P^0)\) with \(P^1(f)=\int fD\,\dd P^0\) for all bounded continuous \(f\). Two finite Borel measures on a metric space which agree on these functions are equal, so \(P^1=D\cdot P^0\). Since \(\EE_{n,p_n}[M_n^{-a}]=\EE_{n,\pc}[M_n^{1-a}]\) is bounded, the roles can be exchanged, and \(P^0=D'\cdot P^1\) with \(D'\in L^a(P^1)\). This holds for every \(a>1\).
\end{proof}

We used continuous functions and not events. An inequality like \(\PP_{n,p_n}[A]\le C\,\PP_{n,\pc}[A]^{1/2}\) for lattice events does not pass to the limit by itself, because weak convergence bounds open sets from one side only.

On a finite graph the density is a function of the number of open edges alone. This identifies the density of the limits. Let \(h_n=t(p_n)-\tc\), \(u_n=h_ng(n)\), and
\[
 X_n=\frac{|\omega|-\EE_{n,\pc}|\omega|}{g(n)} .
\]

\begin{proposition}[Tilting by the energy]\label{prop:tilt}
In the settings \textup{(a)} and \textup{(b)}, let \(n/L(p_n)\) be bounded. Then \(u_n\) is bounded, and \(\sup_n\EE_{n,\pc}[\ee^{s|X_n|}]<\infty\) for all \(s\). Suppose that along a subsequence \(u_n\to u\), and \((S_n,X_n)\) converges in law under \(\PP_{n,\pc}\) to \((S,X)\). Then along this subsequence \(S_n\) converges in law under \(\PP_{n,p_n}\), and the limits \(P^0,P^1\) satisfy
\begin{equation}\label{eq:tilt}
 \frac{\dd P^1}{\dd P^0}(S)=\frac{\E[\ee^{uX}\mid S]}{\E[\ee^{uX}]} .
\end{equation}
\end{proposition}
\begin{proof}
The bound on \(u_n\) is Lemma~\ref{lem:window}. For \(s\in\R\),
\[
 \EE_{n,\pc}[\ee^{sX_n}]=\exp\Bigl(F\bigl(\tc+\tfrac s{g(n)}\bigr)-F(\tc)-\tfrac s{g(n)}F'(\tc)\Bigr).
\]
For large \(n\) the exponent is at most \(\frac{|s|}{g(n)}\) times the increment of \(F'\) between \(\tc\) and \(\tc+s/g(n)\), so it is bounded by Lemma~\ref{lem:osc}. For the finitely many other \(n\) there is nothing to prove. Since \(M_n=\ee^{u_nX_n}/\EE_{n,\pc}[\ee^{u_nX_n}]\), uniform integrability gives for bounded continuous \(f\)
\[
 \EE_{n,p_n}[f(S_n)]=\frac{\EE_{n,\pc}[f(S_n)\ee^{u_nX_n}]}{\EE_{n,\pc}[\ee^{u_nX_n}]}\longrightarrow\frac{\E[f(S)\ee^{uX}]}{\E[\ee^{uX}]} .\qedhere
\]
\end{proof}

If the laws of \(S_n\) under \(\PP_{n,\pc}\) are tight, then subsequences as in the proposition exist, since \(X_n\) is tight. Formula \eqref{eq:tilt} is a version, along subsequences, of the second heuristic argument of \cite[Section~3]{GK}. It does not carry over to the setting (c), where the density is not a function of the energy in \(B_n\) alone.

\section{Sharpness of the window}\label{sec:sharp}

We recall from \cite{SSG} what we need about the space \(\cH\). A quad in the open unit square \(U\) is a homeomorphism \(Q\) from \([0,1]^2\) into \(U\). It is crossed by \(\frac1n\omega\) if an open path in \(Q([0,1]^2)\) joins the images of the left and the right side. An element \(S\in\cH\) is a set of quads with a closedness and a monotonicity property. The topology of \(\cH\) is compact and metrizable. The set \(\{S:Q\in S\}\) is closed for every quad \(Q\), and the set \(\{S:S\cap V\ne\emptyset\}\) is open for every set \(V\) of quads which is open in the uniform distance.

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Theorems~\ref{thm:lattice} and~\ref{thm:limits} show that (i) implies (ii) and (iii). Suppose that (i) fails. Then there is a subsequence with \(n/L(p_n)\to\infty\), with all \(p_n\) on the same side of \(\pc\), and with both laws of \(S_n\) convergent, to \(P^1\) at \(p_n\) and to \(P^0\) at \(\pc\). We show that \(P^0\) and \(P^1\) are mutually singular, and that contiguity fails. This proves the theorem. The bound \eqref{eq:M} is not used here.

\emph{Set-up.} Let \(b\ge b_0\) be an integer with \(b^{-c_0}\le\frac12\), let \(z\) be a vertex next to the centre of \(B_n\), and let \(m=\lfloor n/(4b)\rfloor\). For large \(n\) the box \(\Lambda_{b(m+1)}(z)\) lies in \(B_n\). Let \(A\) be an event that depends on the edges of \(\Lambda_{m+1}(z)\). Given the edges outside \(\Lambda_{b(m+1)}(z)\), both \(\PP_{n,p}\) and \(\phi_p\) are random-cluster measures on this box with some boundary condition. By (I5) any two of these give \(A\) probabilities within a factor \(2\) of each other. Hence, in all three settings and for every \(p\),
\begin{equation}\label{eq:compare}
 \PP_{n,p}[A]\le2\phi_p[A].
\end{equation}

Choose closed squares \(Q_1,Q_2,\dots\) in the interior of the square with centre \((\frac12,\frac12)\) and side \(\frac1{4b}\), such that their concentric enlargements by the factor \(\frac32\) are disjoint and lie in the same square. Let \(r_i\) be the side of \(Q_i\), and view \(Q_i\) as a quad with crossings from left to right. Let \(R_i\) be the concentric rectangle with width \(\frac34r_i\) and height \(\frac54r_i\). Let \(V_i\) be an open set of quads which contains \(Q_i\) and whose elements have uniform distance less than \(\frac18r_i\) from \(Q_i\). Every crossing of a quad in \(V_i\) contains a crossing of \(R_i\) from left to right, and has diameter at least \(\frac34r_i\).

\emph{The critical side.} Reveal the edges outside the enlarged squares, and then those in the enlarged squares one after the other. By (I6) at \(\pc\), where \(L=\infty\), there is \(c>0\) such that for every \(N\) and all large \(n\)
\begin{equation}\label{eq:crit}
 \PP_{n,\pc}[\,R_i\text{ is crossed for all }i\le N\,]\le(1-c)^N,\qquad \PP_{n,\pc}[\,Q_i\text{ is not crossed for all }i\le N\,]\le(1-c)^N .
\end{equation}
Here crossings are crossings by \(\frac1n\omega\), and (I6) is applied to lattice rectangles which approximate \(R_i\) and \(Q_i\). The distances of \(R_i\) and \(Q_i\) from the boundary of the enlarged square are at least \(\frac18r_i\), as (I6) requires.

\emph{Long paths.} Let \(p<\pc\), \(L=L(p)\) and \(\rho>0\). An open path of diameter at least \(\rho m\) in \(\Lambda_{m+1}(z)\) connects two boxes \(\Lambda_L(y)\) and \(\Lambda_L(y')\) with \(y,y'\in z+L\Z^2\) and \(|y-y'|\ge\rho m/2\), if \(m/L\) is large. There are at most \(C(m/L)^4\) pairs. By (I7) such a path has \(\phi_p\)-probability at most \(C(m/L)^4\ee^{-c\rho m/L}\), which tends to \(0\) as \(m/L\to\infty\).

\emph{The case \(p_n<\pc\).} By \eqref{eq:compare} the same is true, with a factor \(2\), under \(\PP_{n,p_n}\). So for each \(i\)
\[
 P^1(Q_i\in S)\le P^1(S\cap V_i\ne\emptyset)\le\liminf_n\PP_{n,p_n}[\,\text{some quad in }V_i\text{ is crossed}\,]=0 .
\]
Let \(E=\{Q_i\notin S\text{ for all }i\}\). Then \(P^1(E)=1\). The set \(\{Q_i\notin S\text{ for all }i\le N\}\) is open, so \eqref{eq:crit} gives \(P^0(E)\le(1-c)^N\) for every \(N\), and \(P^0(E)=0\).

\emph{The case \(p_n>\pc\).} If \(Q_i\) is not crossed, then there is a dual-open path of rescaled diameter at least \(\frac12r_i\) next to \(Q_i\). By \eqref{eq:compare} its probability under \(\PP_{n,p_n}\) is at most twice that under \(\phi_{p_n}\). By duality the latter is the probability of a long open path at the dual parameter \(p_n^*<\pc\). It tends to \(0\), because \(L(p_n^*)\asymp L(p_n)\) \cite[proof of Theorem~1.3]{DM}. Since \(\{Q_i\in S\}\) is closed, \(P^1(Q_i\in S)\ge\limsup_n\PP_{n,p_n}[Q_i\text{ is crossed}]=1\). Let \(E'=\{Q_i\in S\text{ for all }i\}\). Then \(P^1(E')=1\). The set \(\{S\cap V_i\ne\emptyset\text{ for all }i\le N\}\) is open and contains \(E'\), so \(P^0(E')\le(1-c)^N\) for every \(N\) by \eqref{eq:crit}, and \(P^0(E')=0\).

In both cases \(P^0\) and \(P^1\) are mutually singular. Moreover, a crossing of \(Q_i\) contains a crossing of \(R_i\). So if \(N=N_n\) tends to infinity slowly enough, one of the two events in \eqref{eq:crit} has probability tending to \(0\) at \(\pc\) and to \(1\) at \(p_n\). So \(\PP_{n,p_n}\) and \(\PP_{n,\pc}\) are not contiguous.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:power}]
Here \(|p_n-\pc|\asymp n^{-6/5}\), with constants that depend on \(\lambda\). By Lemma~\ref{lem:window}, \(n/L(p_n)\) is bounded if and only if \(n^{-6/5}g(n)=n^{4/5}\Delta(n)\) is bounded. This also holds along subsequences. So (i) and (ii) follow from Theorem~\ref{thm:sharp} and the compactness of \(\cH\). If \(n^{4/5}\Delta(n)\to0\), then \(|h_n|\,g(n)\to0\). By Proposition~\ref{prop:moments}, \(\EE_{n,\pc}[M_{n,p_n}^2]\to1\) in the settings (a) and (b), and the total variation distance tends to \(0\). In the setting (c) the same follows as at the end of the proof of Theorem~\ref{thm:lattice}, since \(g(2bn)\le4b^2g(n)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:four}]
The proofs above use the value of \(q\) only through (I1) to (I8), which hold for \(1<q\le4\), and through \eqref{eq:E}, which for \(q=4\) follows from (H4). In the last proof replace \(\frac65\) by \(\frac32\).
\end{proof}

\section{Extensions}\label{sec:ext}

\paragraph{Other domains.} Let \(G_n\subset\Lambda_n\) be a finite subgraph of \(\Z^2\), and let \(d(x)\) be the largest \(d\ge0\) such that \(G_n\) contains \(\Lambda_d(x)\) with its edges. Suppose that for some \(a>\iota\) and \(C_0\)
\begin{equation}\label{eq:count}
 \#\{x\in G_n:d(x)\le k\}\le C_0n^2\Bigl(\frac{k+1}n\Bigr)^a\qquad(0\le k\le n).
\end{equation}
Then Theorem~\ref{thm:lattice} in the form \eqref{eq:lattice}, Theorem~\ref{thm:limits} and Proposition~\ref{prop:tilt} hold on \(G_n\) for every boundary condition, with constants which depend also on \(a\) and \(C_0\). Only the last sum in the proof of Lemma~\ref{lem:osc} changes. Choose \(\gamma\in(\iota,\min(1,a))\). By \eqref{eq:M} the sum over dyadic layers is
\[
 \sum_{2^j\le n}C_0n^2\Bigl(\frac{2^{j+1}}n\Bigr)^aC\Bigl(\frac n{2^j}\Bigr)^\gamma\Delta(n)\le Cn^2\Delta(n),
\]
because \(a>\gamma\). There are at most \(C_0n^{2-a}\le Cn^{2-\gamma}\le Cg(n)\) vertices with \(d(x)=0\). For Lipschitz domains \(a=1\). More generally, discretizations of a bounded domain are covered if its boundary has upper Minkowski dimension less than \(2-\iota=1/\nu\). This number is \(\frac65\) for \(q=3\).

\paragraph{Potts spins and coloured clusters.} Let \(q=3\), and let the boundary condition be free, or wired with one fixed colour. In the coupling of Edwards and Sokal \cite{ES} the spins are obtained from \(\omega\) by colouring the clusters independently, for every \(p\) in the same way. So the joint law of \((\omega,\sigma)\) at \(p_n\) has the density \(M_{n,p_n}(\omega)\) with respect to that at \(\pc\). Theorem~\ref{thm:limits} therefore holds for every function \(S_n\) of \((\omega,\sigma)\), for example for the crossings by clusters of a given colour, or for the magnetization field. The same is true for \(q=4\) under (H4).

\paragraph{The energy field.} In the settings (a) and (b), let \(|u_e|\le K/g(n)\) for all edges \(e\). Then
\begin{equation}\label{eq:energy}
 \EE_{n,\pc}\Bigl[\exp\sum_eu_e\bigl(\omega_e-\EE_{n,\pc}\omega_e\bigr)\Bigr]\le C(q,\gamma,K).
\end{equation}
To see this, let \(u^*=\max_e|u_e|\). For \(n\le N(q,\gamma,K)\) the exponent is at most \(u^*\) times the number of edges, which is bounded. For larger \(n\) the parameters \(p(\tc\pm u^*)\) are near \(\pc\). Let \(\EE^w\) be the expectation of the model in which the edge \(e\) has the parameter \(p(\tc+w_e)\). The logarithm of the left side of \eqref{eq:energy} is
\[
 \int_0^1\sum_eu_e\bigl(\EE^{su}[\omega_e]-\EE^0[\omega_e]\bigr)\,\dd s .
\]
By monotonicity in all edge parameters each bracket is at most \(\EE^{u^*}[\omega_e]-\EE^{-u^*}[\omega_e]\) in absolute value, where \(\pm u^*\) stands for the constant field. So the logarithm is at most \(u^*\bigl(F'(\tc+u^*)-F'(\tc-u^*)\bigr)\le C(q,\gamma,K)\), by Lemma~\ref{lem:osc}. It follows that the fields
\[
 \frac1{g(n)}\sum_ef(e/n)\bigl(\omega_e-\EE_{n,\pc}\omega_e\bigr)
\]
have uniformly bounded exponential moments for every bounded function \(f\). This is a lattice form of the condition on exponential moments in \cite[Section~1.2]{GK}. They consider it likely that the energy exists as a random field for \(q=3\) and \(q=4\), in contrast to \(q=2\).

\section{The contrast with \texorpdfstring{\(q\le2\)}{q <= 2}}\label{sec:two}

For \(1<q<2\) the exponent \(\iota\) is larger than \(1\), and the lattice laws separate already in the window.

\begin{proposition}\label{prop:lattice-singular}
Let \(1<q<2\), \(p_n\to\pc\), and \(n\ge L(p_n)/A\) for some constant \(A\ge1\). Then for all boundary conditions \(\xi_n\) the total variation distance between \(\phi^{\xi_n}_{B_n,p_n}\) and \(\phi^{\xi_n}_{B_n,\pc}\) tends to \(1\).
\end{proposition}
\begin{proof}
Let \(\mu,\nu\) be the two measures at \(\pc\) and at \(p_n=p(\tc+h)\), and \(H=\E_\mu[(\dd\nu/\dd\mu)^{1/2}]\). Then \(1-\dtv(\mu,\nu)\le H\). By \eqref{eq:second} with \(\alpha=\frac12\),
\[
 -\log H=\tfrac12\bigl(F(\tc)+F(\tc+h)-2F(\tc+\tfrac h2)\bigr)\ge\tfrac{h^2}8\min F'',
\]
where the minimum is over the interval between \(\tc\) and \(\tc+h\). Covariances are nonnegative by FKG, and by finite energy \(\phi[\omega_e]\in[c,1-c]\). So \(F''=\Var|\omega|\ge\sum_e\Var(\omega_e)\ge cn^2\). By (I1), \(g(\ell)\le Cg(n)\) for \(\ell\le n\), and \(g(\ell)\le(\ell/n)^2g(n)\) for \(\ell\ge n\). With (I3) this gives \(|h|\ge c/g(L(p_n))\ge c(A)/g(n)\). Hence
\[
 -\log H\ge c(A)\,\frac{n^2}{g(n)^2}=\frac{c(A)}{(n\Delta(n))^2} .
\]
By \cite[Theorem~1]{PeiTorus} or \cite[Theorem~1.1]{PeiMix}, \(\Delta(n)=n^{-\iota+o(1)}\) with \(\iota>1\), so the right side tends to infinity.
\end{proof}

This does not imply that the scaling limits are singular for \(1<q<2\), which we do not prove. A lattice event that separates the two laws may be invisible in the limit.

For \(q=2\) one has \(\Delta(n)\asymp1/n\) \cite[Theorem~1.13]{DM}. So \(g(n)\asymp n\), and \(\sum_{d\le n}\Delta(d)\asymp\log n\) is larger than \(n\Delta(n)\) by a logarithm, as is the second sum in Lemma~\ref{lem:sums}(i). With these changes the proof above gives only \(\log\E_\mu[M^2]\le C\log n\) for \(|h|\asymp1/n\). For the free boundary condition this is the right order. The covariances in the proof of \cite[Lemma~2.1]{GK} give a variance of at least \(cn^2\log n\) for the number of open edges in a box of half the size, uniformly in the window. By FKG, \(\log\E_\mu[M^2]\) and \(-\log H\) are at least \(c\log n\), and the lattice laws separate. That the limits are singular is \cite[Theorem~2.5]{GK}, and it needs an additional argument. So our method stops exactly where the result becomes false.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}